\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{The dephasing rate of a spin in a two-dimensional random quantum circuit}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How much can interference slow the dephasing of a spin in a random
quantum circuit? We study charge-conserving Haar gates driven by Poisson
clocks on the square lattice, with a stationary product bath. At half
filling and fixed positive coupling the mean squared coherence decays as
$\exp[-(\pi^3/2+o(1))t/\log t]$. Our upper bound on the full average
matches the single-history lower bound of Jacoby, von Keyserlingk,
Gopalakrishnan and McCulloch. We determine all positive moments and upper tails for one
probe in the weak-coupling crossover. At half filling the optimal density
changes continuously for the second moment and discontinuously at every
higher even order. Several probes lead to a capacity problem. The key
step is to bound the cost of changing how quantum histories are paired
between the probe and the distant bath.

\end{abstract}

\section{Can the bath avoid paying for a fluctuation?}

One way for a qubit to retain memory is for the conserved charge
to stay away from its location. McCulloch et al.~\cite{diffusion}
studied this mechanism in one dimension. In two dimensions the
probability of such a fluctuation still decays more slowly than
an exponential in time.
Jacoby, von Keyserlingk, Gopalakrishnan and McCulloch~\cite{jacoby}
use one such history to bound the average coherence squared from below.
The sum over quantum histories might do better. Indeed, if one only
inspects the interaction at the qubit, another way of pairing the
copies removes its cost altogether.

We prove that the alternative cannot improve the leading rate.
The important distinction is between changing a pairing at one
site and extending that change to the rest of the lattice.
In the maximally mixed bath at fixed positive coupling, the answer is
\[
  \mathbb E|C|^2
  =\exp\left[-\left(\frac{\pi^3}{2}+o(1)\right)\frac{t}{\log t}\right].
\]
This is a statement about an average. It does not turn the average
into a typical value for one circuit.

\subsection{Experiment}
On the square lattice put a qubit at each site. Each bond has an independent Poisson clock of rate two. A ring applies a fresh Haar gate in \(U(1)\times U(2)\times U(1)\) on the sectors with zero, one and two occupied sites. The bath starts in \(K=\operatorname{diag}(1-p,p)^{\otimes V}\) with \(0<p<1\) on a box of \(V\) sites. Take the infinite-volume limit first.

An impurity in the state \(|+\rangle\) couples to the origin at rate \(\lambda\) through \(\exp(iJ Z_a Z_0/2)\) with independent uniform \(J\in[0,2\pi]\). The two conditional bath circuits \(U_+,U_-\) have identical bath gates and opposite signs of the local rotation. The absolute coherence is the trace-norm distance of the impurity from \(I/2\) and equals

\[ |C|=|\operatorname{Tr}(U_+ K U_-^\dagger)|.\]

For several sites use independent coupling clocks, with the same two alternatives at every site. This measures joint coherence between the all-up and all-down branches. It differs from multiplying marginal coherences.

\href{https://arxiv.org/html/2612.35630v1}{Jacoby et al., arXiv:2612.35630v1} derive the lower bound in their Eq. (7) by isolating a single history and solving the classical exclusion survival problem, Eqs. (8)-(16) and (21)-(34). Their discussion after Eq. (16) explicitly leaves the quantum upper bound open. Supplement S6.4 estimates corrections by power counting. The impurity can instead select a different pairing of replicas, which already obeys the local constraint without depleting any charge. The issue is the cost of reaching it. The result below covers their maximally mixed bath. The exact rate excludes coherent product inputs such as \(|+\rangle^{\otimes V}\).

\subsection{From a spin to an operator}
Set $C=\operatorname{Tr}(U_+ K U_-^\dagger)$. Tracing out the bath
in the two branches of $|+\rangle$ gives the impurity state
\[
 \rho_a=\frac12\begin{pmatrix}1&C\\ \overline C&1\end{pmatrix}.
\]
The eigenvalues of $\rho_a-I/2$ are $\pm|C|/2$, which explains
the trace norm normalization. Since the gates preserve charge,
they commute with $K$. Thus $C$ is the Hilbert--Schmidt inner
product of $\sqrt K$ with $U_+\sqrt K U_-^\dagger$.

For $|C|^{2k}$ take $k$ copies of this inner product and $k$
conjugate copies. In a finite box a clock of rate $\nu$ acts
on the resulting tensor by a random unitary with mean $P$.
During a time interval $h$ its mean action is
$I-\nu h(I-P)+O(h^2)$. The chance of two or more rings among
all clocks is $O(h^2)$. Independence of successive intervals
therefore gives
\[
 F'(t)=-\sum_j \nu_j(I-P_j) F(t),\qquad F(0)=I
\]
for the mean evolution $F$. This argument requires no commutation
between clocks. On a bond, averaging the unitary representation
against Haar measure gives a projection. Invariance under inversion
makes it self-adjoint and invariance under multiplication makes it
idempotent with range the invariant vectors. A uniform probe angle
instead averages each phase $e^{imJ}$ to the indicator of $m=0$
for integer $m$. These are the two local terms in the operator below.

\subsection{Reading the proof}
For the fixed-coupling answer, Section~\ref{sec:1} suffices.
With one site at half filling, $c=1$ and $b=\pi/4$ in
Theorem~\ref{thm:moment}. Setting $s=2$ gives
$4\pi s b^2/c=8\pi(\pi/4)^2=\pi^3/2$.
The lower bound
on the moment uses a trial density. The reverse inequality identifies
the local states with small energy and proves that a change of pairing
costs at least as much as pushing the density to an endpoint.
Compare the classical occupation-time rate~\cite[Theorem~2.4]{landim}
and the permutation ground states~\cite[arXiv v2, Eqs.~(32)--(34)]{hearth}.
Section~\ref{sec:2} conditions on the probe events to reach nonintegral powers
and all upper-tail thresholds. Section~\ref{sec:3} allows several sites to see
the same pulse. The last two sections explain how the onset of the
density shift depends on the moment order.

\section{Moments, weak coupling and separated probes}\label{sec:1}

\begin{statementblock}{Theorem}{moment}{One or several probes}

Write \(L=t/\log t\), \(\theta_0=\arcsin\sqrt p\), \(b=\min(\theta_0,\pi/2-\theta_0)\), \(\phi_q(J)=(1-q)e^{iJ}+qe^{-iJ}\) and \(g_r(q)=1-\int|\phi_q|^r\,dJ/(2\pi)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  For a single probe and \(\lambda(t)\log t\to\beta<\infty\), every positive even integer \(r\) satisfies

  \[\lim -L^{-1}\log\mathbb E|C|^r
   = \min_{0\le\theta\le\pi/2}
    \{4\pi r(\theta-\theta_0)^2+\beta g_r(\sin^2\theta)\}.\]

  Denote the minimum by \(A(r)\). At half filling and \(r=2\) the onset of a nonzero optimal displacement is at \(\beta=4\pi\). Indeed the cost at displacement \(u\) is \(8\pi u^2+(\beta/2)\cos^2(2u)\), and \(|\sin(2u)|<2|u|\) for \(u\ne0\). The real-order extension in the next section gives the same formula for \textbf{every real \(r>0\)}, and a tail law.
\item
  Take a fixed finite nonempty list of sites \(z_i=z_i(t)\) with \(\lambda_i(t)\log t\to\infty\). Suppose the limits defining \(Q\) exist. Set

  \[ Q_{ij}=\lim\left(1-\frac{2\log(1+|z_i-z_j|)}{\log t}\right)_+,
   \quad c=\min_{w_i\ge0,\ \sum w_i=1} w^\top Qw.\]

  Then for \textbf{every real \(s>0\)}

  \[ \lim -L^{-1}\log\mathbb E|C|^s=4\pi s b^2/c .\]

  For two sites a distance \(t^{a+o(1)}\) apart, \(a\ge0\), the factor \(1/c\) is \(1/(1-a)\) up to \(a=1/2\) and two thereafter.
\end{enumerate}

\end{statementblock}

Both are annealed statements. Set \(D=4\pi b^2/c\). In case 2, for each \(\epsilon>0\), the probability of \(|C|\ge e^{-(D-\epsilon)L}\) decays faster than \(e^{-AL}\) for every fixed \(A\) by Markov\textquotesingle s inequality. The probability of \(|C|\ge e^{-(D+\epsilon)L}\) is at least \(e^{-o(L)}\) by the first two moments and Cauchy-Schwarz. This need not tend to one.

\subsection{The classical witness and its price}\label{the-classical-witness-and-its-price}

We first bound the decay rate from above. A single history need not be optimal at weak coupling. Until the change of measure below \(r\) is a fixed positive even integer.

Take a trial density \(q\) and multiply one factor \(h(J)=\phi_q(J)|\phi_q(J)|^{r-2}\) per coupling ring to form \(B\). Haar averaging one copy exchanges the occupations with probability one half on a bond ring. Thus \(\mathbb E[C\overline B]\), choosing the displayed trace convention, is the equilibrium expectation for unit-rate symmetric exclusion with a killing potential at a probe of

\[  \lambda(1-a_z),\qquad
  a_z=\int e^{iJ(1-2z)}\overline{h(J)}\,dJ/(2\pi),
  \quad z=0,1.\]

Indeed the initial matrix is diagonal and each local phase multiplies a diagonal coefficient. Poisson averaging gives the potential. Both \(a_z\) are real and at most one. Their average under density \(q\) is \(1-g_r(q)\). Also \(\mathbb E|B|^{r/(r-1)}=\exp[-\lambda t g_r(q)]\) for one probe. Apply Holder\textquotesingle s inequality to \(\mathbb E[C\overline B]\).

Here is the needed survival estimate. In counting measure the initial and final vector is \(\Omega=\sqrt K\) interpreted as a vector of diagonal entries. The positive operator in the negative exponential is a sum of \(I-\mathrm{swap}\) over bonds and the killing potentials. Its semigroup has nonnegative entries. Replace both copies of \(\Omega\) by the unit product vector with factors \((\cos\theta_x,\sin\theta_x)\) divided by the maximum ratio of its entries to those of \(\Omega\). This only decreases the matrix element. That ratio costs at most \(\exp[O_p(M)]\) where \(M\) sites change. Jensen\textquotesingle s inequality on the trial spectral measure gives a further lower bound with exponent minus \(t\) times the trial energy

\[  \sum_{x\sim y}\sin^2(\theta_x-\theta_y)
   + \sum_i\lambda_i\big(1-\mathbb E_{\sin^2\theta_{z_i}}a_z\big).\]

Each edge is counted once. For one site interpolate from \(\theta\) to \(\theta_0\) by the radial logarithm out to radius \(R=\sqrt t/\log t\), constant inside radius two. Use unit cell averages. The edge energy is at most the continuum Dirichlet integral by integrating each difference along unit segments and applying Jensen. It is at most \((4\pi+o(1))(\theta-\theta_0)^2/\log t\) and \(M=o(L)\). Taking \(q=\sin^2\theta\), Holder now charges \(r\) times the edge cost and only once the potential cost. This gives the asserted upper bound on the rate in case 1.

For case 2 choose \(q=0\) or \(1\) at the nearer endpoint for every probe. Then \(|B|=1\) and there is no killing cost at that endpoint. Define \(u_i(x)=[\log(R/\max(2,|x-z_i|))]_+\). Integration by parts gives

\[ \int\nabla u_i\cdot\nabla u_j
  =2\pi [\log(R/\max(2,|z_i-z_j|))]_+ + O(1).\]

Indeed \(-\Delta u_i\) is \(2\pi\) times the difference of uniform circle measures at radii two and \(R\). The inner average incurs bounded error and the outer average is bounded by integrability of the logarithmic singularity on a unit circle, uniformly in its displacement. For a minimizing \(w\), \((Qw)_i\ge c>0\) by varying toward each vertex. The minimum of \(\sum w_i u_i\) over the probe cells is at least \((c-o(1))(\log t)/2\). Divide by that minimum, truncate at one and use the result to interpolate from \(\theta_0\) to the endpoint before cell averaging. The energy is at most \((4\pi+o(1))b^2/(c\log t)\), proving the required moment lower bound.

\subsection{Keep all the quantum histories}\label{keep-all-the-quantum-histories}

Write \(r=2k\). Vectorize \(k\) copies of \(U_+\sqrt K U_-^\dagger\) and \(k\) copies of its adjoint. Their tensor product has norm one. At a site write its row and column bits as \(x,y\in\{0,1\}^r\). The initial and testing vector \(v\) consists of \(r\) vectorized \(\sqrt K\) factors. All the circuits commute with \(K\). Independence and Poisson averaging give

\[  \mathbb E|C|^r=\langle v,e^{-tH}v\rangle,\qquad
  H=2\sum_e(I-P_e)+\sum_i\lambda_i(I-T_{z_i}).\]

Here \(P_e\) projects onto invariants of \(U^{\otimes r}\otimes\overline U^{\otimes r}\) on a bond for the charge-preserving group. At the probe \(T\) is the diagonal projection onto

\[ \sum_{a=1}^r \sigma_a (1-x_a-y_a)=0,\qquad
 \sigma=(\underbrace{1,\ldots,1}_{k},\underbrace{-1,\ldots,-1}_{k}).\]

The signs follow because the left and right rotations have the same sign in the off-diagonal impurity block. The averaged semigroup applied to \(v\) stays in \(|x|=|y|\) at every site. The diagonal gates impose this on the range of each bond projector, and all other terms preserve it.

Set \(\psi=e^{-tH/2}v/\|e^{-tH/2}v\|\), and \(E=\langle H\rangle_\psi\). Convexity of the log Laplace transform in the duration, with the rates and locations held fixed, gives

\[ t E\ \le\ -\log\langle v,e^{-tH}v\rangle=O(L).\]

Thus \(E=o(1)\). It suffices to bound this one energy from below. All estimates apply on arbitrarily large boxes containing the relevant disks with a growing margin. The thermodynamic limit of the moment exists at fixed time by the Poisson backwards light cone. For instance, a specified ordered path of \(n\) bond rings costs at most \((2t)^n/n!\) and there are at most \(4^n\) paths per source.

\subsection{Which local states can have vanishing energy?}\label{which-local-states-can-have-vanishing-energy}

Let \(S_e\) exchange the two sites including all their legs. Since swap belongs to the gate group, \(2(I-P_e)\ge I-S_e\). On every fixed patch, any local limit of \(\psi\) is therefore supported on symmetric tensors. Taking increasingly large patches about any sequence of bulk sites and a diagonal subsequence gives on each finite set a mixture of \(|u\rangle\langle u|^{\otimes n}\) with the same mixing measure. For completeness, on \(m\) symmetric sites measure all but \(\lfloor\sqrt m\rfloor\) sites with the coherent-state resolution \(D_{m-\lfloor\sqrt m\rfloor}
|u\rangle\langle u|^{\otimes(m-\lfloor\sqrt m\rfloor)}du\), where \(du\) is Haar and \(D_j\) the symmetric dimension. This resolution follows by unitary invariance and trace. The mean overlap of the conditional remainder with the corresponding power of \(u\) is \(D_{m-\lfloor\sqrt m\rfloor}/D_m\to1\). The trace-distance bound for a pure reference, partial trace and compactness give the assertion simultaneously for each fixed \(n\).

Almost surely \(u\otimes u\) is invariant on the bond. Under the law \(P(x,y)=|u_{xy}|^2\) the varying row bits are independent. Every varying column bit copies one of them by a permutation, while frozen bits can be matched by value. Here is a direct proof.

\begin{itemize}
\tightlist
\item
  Diagonal gates on the bond give \(x\cdot x'=y\cdot y'\) for any two support strings \((x,y),(x',y')\), by varying the phase on \(11\). Thus either half identifies the other, by equality of distances.
\item
  If \(x_a=0,x'_a=1\), use the complexified infinitesimal gate \(|10\rangle\langle01|\) on the rows, with negative transpose on the columns. This follows by taking linear combinations of the two Hermitian hopping generators. In the coefficient with rows \(x+e_a,x'-e_a\) and columns \(y,y'\) the row term is unique by the preceding identification. It must be cancelled by the column term from \((x+e_a,y+e_b),(x'-e_a,y'-e_b)\) for some \(b\). This term is unique too. Taking differences of the inner-product identities shows \(z_a=w_b\) on every support string \((z,w)\).
\item
  Distinct varying rows must use distinct columns since the move just produced changes only one bit on each side. Flips generate the full subcube. The equality of the two amplitude products says the ratio for flipping \(a\) is independent of all other bits. This proves the product assertion, and the inner-product identity excludes any other varying columns.
\end{itemize}

\subsection{Why the far field cannot switch pairings}\label{why-the-far-field-cannot-switch-pairings}

Under \(|\psi|^2\) on any disk of radius \(\sqrt t\), the spatial mean of any fixed bounded local function of \((x,y)\) converges in probability to its mean for independent Bernoulli-\(p\) row bits with \(y=x\). We need both parts of this assertion.

Before normalization \(\psi\) is an average of products of vectorized unitaries times \(\sqrt K\). Every sample has exactly the product law \(K^{\otimes r}\) on rows. Consequently the probability of any row event after normalization is at most \(e^{O(L)}\) times its product probability, by convexity of squared norm. Fixed local averages have tails \(e^{-\Omega(t)}\) at fixed deviation by partitioning the translates into finitely many disjoint classes of patches and using bounded-variable concentration.

For a fixed leg \(a\), flatten the unnormalized tensor between that pair of row and column strings and everything else. Its nuclear norm is at most one by the same product representation. This matrix is block diagonal by the entire string \(\delta=x_a-y_a\), since the other legs determine it by local charge balance. A block with \(h\) nonzeros has Frobenius norm at most \(\max(p,1-p)^{h/2}\) because its rows fix \(h\) bits. The sum of the block Frobenius norms is at most one by nuclear norm additivity. Hence the probability of at least \(\epsilon t\) mismatches is at most \(e^{O(L)}\max(p,1-p)^{\epsilon t/2}\). Changing the mismatched sites affects a vanishing fraction of any fixed patches. This proves the assertion.

\subsection{Measuring distance to the unperturbed state}\label{measuring-distance-to-the-unperturbed-state}

For a local product component \(P\) above let \(q_a=P(x_a=1)\). Call a row active if it varies and \(x_a=y_a\) almost surely. Define

\[ d_a(P)=
 \begin{cases}
 \min\{b,|\arcsin\sqrt{q_a}-\theta_0|\}&\text{if active},\\
 b&\text{otherwise},
 \end{cases}
 \quad F(P)=\sum_a d_a(P)^2 .\]

The probe penalty obeys

\[ P(I-T)\ \ge\ \frac1r\sum_{a\ {\rm active}}g_r(q_a).\]

Indeed use the uniform angle integral for the event \(T\). Each active bit is independent of every other pair of bits and supplies a factor \(\phi_{q_a}(\pm J)\). Bound the remaining characteristic function by one in modulus and the product of the \(r\) moduli, including ones, by the average of their \(r\)th powers.

We next turn \(F\) into a scalar field whose Dirichlet energy costs at most the bond energy. The square root must be taken \textbf{after} averaging over the local components. Averaging the distance first would lose the weak-coupling bound for a mixture of phases.

Smooth the function \(f(q)=\min\{b,|\arcsin\sqrt q-\theta_0|\}\) in the angular variable to a nonnegative one-Lipschitz function equal to \(b\) near both endpoints. This can be done with uniform error \(\epsilon\) by increasing the absolute displacement slightly before truncating and mollifying. Write \(f_\epsilon\) for the result as a function of \(q\). On the full probability simplex extend the squared distances by summing

\[  b^2+\chi(P(x_a\ne y_a))(f_\epsilon(q_a)^2-b^2)\]

over \(a\), to form \(F_\epsilon\). Here \(\chi\) is smooth, equal to one near zero and zero beyond a sufficiently small positive threshold, taking values in \([0,1]\). On an unmatched varying row the mismatch probability is at least \(\min(q_a,1-q_a)\) by independence. Choose the threshold inside the endpoint plateaux. On each product component the function is within \(O_r(\epsilon)\) of \(F\) and satisfies

\[ \operatorname{Var}_{Z\sim P}\big[\partial_Z F_\epsilon(P)\big]
 \le F_\epsilon(P).\]

Here \(\partial_Z\) differentiates by the probability mass at symbol \(Z\). Only active bits contribute, and those bits are independent with \(q(1-q)(2f_\epsilon f_\epsilon')^2\le f_\epsilon^2\).

Choose \(m\) distinct offsets in \(3\mathbb Z^2\). Form the empirical distribution \(\widehat P_z\) on the translated offsets and put \(B_z=\mathbb E_\psi F_\epsilon(\widehat P_z)\), \(G_z=\sqrt{B_z+\eta}\) for fixed \(\eta>0\). For a positive coordinate direction \(e\) translate the offsets one at a time, in a fixed order. At offset \(u\) the change \(g\) in the statistic is antisymmetric under the site exchange on the bond \(j=(z+u,z+u+e)\). Thus

\[ |\mathbb E_\psi g|
 \le\sqrt{2\langle I-S_j\rangle_\psi}\,
      (\mathbb E_\psi g^2)^{1/2}.\]

This follows by subtracting the swapped expectation and using Cauchy-Schwarz on the difference of squared absolute amplitudes. Uniformly over bulk translates and offsets,

\[ m^2\mathbb E_\psi g^2\le 2 B_z + o_m(1)+o_t(1)\]

with \(t\) taken to infinity first. To see this, take any local limit. Given its component \(P\), the \(m-1\) other symbols and both replacements are independent samples from \(P\). The scaled difference is, up to vanishing mean-square error, the difference of two derivatives at \(P\). This follows uniformly in \(P\) by Taylor\textquotesingle s theorem and the multinomial variance bound with smoothing fixed. The same argument replaces the mean statistic by \(F_\epsilon(P)\) with vanishing error. Compactness makes the estimate uniform for fixed \(m\).

Sum the \(m\) changes and divide by \(G_z+G_{z+e}\). For fixed offsets \(B_z-B_{z+e}=o_t(1)\) uniformly by symmetry of every local limit. For \(m\) sufficiently large and then \(t\) sufficiently large, the slack \(\eta\) absorbs the errors. Cauchy-Schwarz gives

\[ (G_z-G_{z+e})^2\le \frac1m\sum_u
       \langle I-S_{(z+u,z+u+e)}\rangle_\psi .\]

Summing over any needed bulk edges bounds the field energy by the bond part of \(E\). At the probes take a subsequence with respective local mixing measures \(\nu_i\). In the limit \(t\to\infty\), \(m\to\infty\), \(\epsilon,\eta\downarrow0\), the values \(G_{z_i}\) tend to \(\sqrt{\int F\,d\nu_i}\). Their spatial averages on disks of radius \(\sqrt t\) tend to zero by the far-field assertion, Jensen\textquotesingle s inequality and \(F=0\) for the unperturbed product component.

\subsection{The resistance and the matching lower bound on energy}\label{the-resistance-and-the-matching-lower-bound-on-energy}

For any fixed probability weights \(w_i\) send \(w_i\) units from each \(z_i\) to the uniform distribution on its disk of radius \(\sqrt t\). A flow exists with total squared current at most \((w^\top Qw+o(1))\log t/(4\pi)\) on unit edges. Here are details of the constant. Use the continuum radial current

\[ J_i(x)=\frac{x-z_i}{2\pi |x-z_i|^2}
             (1-|x-z_i|^2/t)_+\]

and take fluxes through unit cell faces. The divergence theorem gives the required distribution weighted by cell intersections, which changes averages by \(o(1)\). Smooth the point source to a uniform disk of radius \(1/4\) inside its own cell without changing the fluxes. The discrete squared norm of the weighted sum differs from its continuum integral by \(O(1)\). On cells at distance \(s\) from one center the current is \(O((1+s)^{-1})\) and its variation is \(O((1+s)^{-2})\). Products of these bounds summed over cells are uniformly bounded even for different centers by Holder with exponents three and \(3/2\). Finally each smoothed current differs in bounded \(L^2\) norm from \(-\nabla u_i/(2\pi)\) with outer radius \(\sqrt t\) instead of \(R\). The preceding logarithmic integral gives the claim, since the cross error is \(O(\sqrt{\log t})\).

Sum the field drops against this flow and use Cauchy-Schwarz. In the specified order of limits the bond energy times \(\log t\) has lower limit at least

\[ 4\pi\,\frac{(\sum_i w_i\sqrt{\int F\,d\nu_i})^2}{w^\top Qw}.\]

All subsequence arguments can start with a sequence attaining the lower limit of the total scaled energy.

In case 1 this gives \(4\pi\int F\,d\nu_1\). Add the probe penalty multiplied by \(\beta\) and apply the active-bit bound. Each bit costs at least \(1/r\) times the stated minimum. For a truncated or inactive bit use the nearer endpoint as competitor, where the penalty vanishes. Otherwise use its own angle. This matches the witness.

In case 2 the probe penalty tends to zero at every probe by \(E=O(1/\log t)\). No active bit can survive there since \(g_r(q)>0\) for \(0<q<1\). Thus \(F=r b^2\) there. Choosing minimizing weights gives the required rate. Log convexity in the moment order extends the linear limiting log moments from the even integers and zero to all positive orders, by bounding each secant slope between neighboring ones (using a later secant for orders below two). The same argument settles \(\beta=0\) in case 1.

\section{All real orders on the weak-coupling scale}\label{sec:2}

\begin{statementblock}{Theorem}{tail}{Positive real orders and upper tails}

For case 1 above the formula for \(A(s)\) holds at every real order \(s>0\). Set \(A(0)=0\). For every \(x\ge0\),

\[ \lim -L^{-1}\log\Pr\{|C|\ge \exp[-xL]\}
       = I(x):=\sup_{s\ge0}\{A(s)-s x\}.\]

In particular no differentiability hypothesis is required. Thresholds in a jump of the optimal slope are obtained by using two tilted probe laws consecutively. Their witnesses favor the same charge and have positive correlation. The rate vanishes exactly for \(x\) at least

\[ D_0=\min_{0\le d\le b}\{4\pi d^2-2\beta\log\cos(b-d)\}.\]

This gives a one-sided decay bound in probability. It does not identify the typical rate.

\end{statementblock}

For \(s\ge1\) the classical witness still gives the lower bound on the moment. Use Holder directly with \(s\) in place of the even order, and at one take \(h=\phi_q/|\phi_q|\) wherever defined, zero otherwise. The issue is the upper bound. Interpolation between even orders can lose in the exponent. We prove a conditional estimate before averaging over the probe clock.

\subsection{A block with a given list of events}\label{a-block-with-a-given-list-of-events}

Fix an even integer \(r\ge s\), and write \(H_0\) for the bond Hamiltonian. Condition on the times and angles of all probe rings. The conditional moment of order \(r\) is now the matrix element of successive bath evolutions \(e^{-u H_0}\) and diagonal unitaries \(D_J\) with entries \(\exp[iJ\sum_a\sigma_a(1-x_a-y_a)]\) at the probe. This follows by averaging the bond clocks only. All factors contract the norm.

In units of \(\log t\), consider a block of fixed length \(K_0>0\), with finitely many fixed interior events at distinct times and angles \(J_1,\ldots,J_n\). Normalize the entering vector to one. Assume it comes from the preceding conditioned evolution of \(v\) with norm at least \(e^{-B L}\) before normalization, for a fixed \(B\). We claim that the outgoing norm is bounded, uniformly in such histories, by

\[ \max_{0\le d\le b}
 \left[e^{-4\pi K_0 d^2}\prod_{l=1}^n
   \sqrt{1-\sin^2 J_l\,\sin^2(2b-2d)}\right]^r+o(1).             \tag{1}\]

First prove this when the outgoing norm is bounded below by a fixed positive constant. The general upper bound follows by subsequences.

Let \(\xi\) be the evolving vector, with no further normalization. The distant-boundary bounds still hold since the conditioned evolution is still an average of products of unit tensors and obeys the local charge balance. In particular the same concentration holds for the normalized vector after multiplying by any bounded diagonal function, provided the resulting norm stays bounded below.

\subsection{Keeping one local distribution throughout a block}\label{keeping-one-local-distribution-throughout-a-block}

Use the empirical distribution \(P_R\) of single-site symbols on the square of radius \(R=\lceil(\log t)^2\rceil\) around the probe. Write \(\mu_\xi\) for its law under \(|\xi|^2\), a subprobability. We give three estimates for a fixed real Lipschitz mask \(h=h(P_R)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Identification.} For vectors of norm at most a constant with bond energy \(O(1/\sqrt{\log t})\), a bounded single-site function at the probe can be replaced in a matrix element by its average under \(P_R\), with error \(o(1)\). Both vectors must obey this energy bound. A bounded function of \(P_R\) may multiply the test. Indeed translate the test through the square. Its change across an edge is bounded by a constant times the sum of the two norms \(\|(I-S_e)\xi\|\) for the two vectors, by swapping both arguments. The empirical multiplier is unchanged by the swap. A unit flow to the uniform square distribution has squared norm \(O(\log R)\). For example successively replace the uniform distribution on concentric squares of doubling side by the next uniform law, with a last ratio at most two. Spread one coordinate at a time on each row or column by cumulative differences. Each stage has current \(O(1/l)\) per edge in a square of side \(O(l)\) at scale \(l\), giving total current \(O(1/(1+|x|))\) at \(x\). Cauchy-Schwarz and the exchange bound give error \(O(\sqrt{\log R}/(\log t)^{1/4})\).

  For diagonal expectations the same replacement holds successively for finitely many fixed test sites. Arrange the sites at mutual distances at least four by local symmetry in the limit. Avoid the other sites in each flow by rerouting through the surrounding eight-site rings and transferring their target masses to adjacent vertices, an \(O(1)\) energy change and \(O(R^{-2})\) average change. Moving the source a fixed distance also costs bounded energy. Thus whenever \(\mu_\xi\) converges, the joint limiting law of fixed symbols conditional on its variable \(P\) is iid with law \(P\). Consequently the limit is supported on the product components classified above. Indeed moments of all degrees determine a measure on the compact probability simplex, so the mixing law of symbols agrees with the one obtained from the local quantum states.
\item
  \textbf{Localization.} In physical time \(u\) during bath evolution,

  \[\frac{d}{du}\|h\xi\|^2
   =-2\langle h\xi,H_0 h\xi\rangle+O_h(R^{-2}).\]

  The error is a double commutator. Each of the \(O(R^2)\) relevant bond terms changes empirical frequencies by \(O(R^{-2})\). In each fixed-size local matrix, entries in the double commutator are multiplied by the squared mask difference. This also proves the estimate with arbitrary initial vector of norm at most one. For vectors in this block of energy \(O(1/\sqrt{\log t})\),

  \[ (\log t)\langle h\xi,H_0 h\xi\rangle
      \ge 4\pi\int h(P)^2 F(P)\,d\mu_\xi(P)-o(1).             \tag{2}\]

  Extend \(F\) continuously and nonnegatively to the full simplex, possible since the earlier smooth approximants converge uniformly on the compact component laws. If the masked norm tends to zero (2) follows by boundedness. Otherwise pass to a converging subsequence for the measures, with bounded scaled masked energy or there is nothing to prove. Apply the single-probe resistance bound to the normalized masked vector. Its mixing measure is identified by part 1 with the normalized weak limit of \(h^2\mu_\xi\). Its distant boundary is unchanged, as noted above. This proves (2), uniformly by subsequences.

  In particular across a bath gap of scaled length \(a>0\), the limiting measures satisfy

  \[    \mu_{\rm end}\le e^{-8\pi a F}\mu_{\rm start}.            \tag{3}\]

  Omit the first \(\sqrt{\log t}\) physical time units if necessary, during which every masked squared norm can increase by only \(o(1)\). Thereafter spectral calculus gives the energy bound of part 1. In scaled time \(v\) test with the moving mask \(h(P)e^{-4\pi(a-v)F_\delta(P)}\), where \(F_\delta\) is a Lipschitz approximation to the continuous extension with sup error at most \(\delta\). In (2) these masks form a compact family with bounded Lipschitz constants for fixed \(\delta\). The derivative of the mask cancels the energy bound up to \(O(\delta)\). Integrate and let \(\delta\) decrease to zero, then use density of squared Lipschitz functions among nonnegative continuous tests.
\item
  \textbf{One ring.} Let \(\xi\) be the pre-ring vector and \(\zeta=e^{-u H_0}D_J\xi\) with \(u=\sqrt{\log t}\). For \(a_J(P)=\mathbb E_P D_J\), the limiting measures satisfy

  \[       \mu_\zeta\le |a_J|^2\mu_\xi .                        \tag{4}\]

  Indeed \(\|h\zeta\|^2=\langle e^{-uH_0}h^2\zeta,D_J\xi\rangle\). Both vectors testing the diagonal phase have the required energy, by the preceding positive bath gap and spectral calculus. Replace \(D_J\) by \(a_J(P_R)\) using part 1. The resulting expression is bounded by \(\|h\zeta\|\cdot\|h e^{-uH_0}a_J(P_R)\xi\|\). The second factor is at most \(\|h a_J(P_R)\xi\|+o(1)\) by localization. This proves (4) after taking limits.
\end{enumerate}

Pass to subsequences at the finitely many endpoints. Combine (3) and (4), assigning the negligible initial part of each post-ring gap to (4). The first positive gap ensures that the remaining mass is on component laws. Hence the final norm is at most the supremum there of \(e^{-4\pi K_0 F(P)}\prod_l|a_{J_l}(P)|\) in the limit. Each active bit contributes one modulus. Bound each inactive one by one, take the nearer endpoint direction for every bit and optimize separately. This proves (1).

\subsection{Averaging the block estimate}\label{averaging-the-block-estimate}

Take \(\lfloor L/K_0\rfloor\) successive blocks. The remaining time only contracts. Conditional power means bound the order-\(s\) moment by the conditional order-\(r\) moment raised to \(\alpha=s/r\). If the evolving norm falls below \(e^{-BL}\), its contribution is at most \(e^{-\alpha BL}\). On other paths multiply the successive block norm ratios to power \(\alpha\). The conditional mean of each such factor given the past is at most \(M(K_0)+o(1)\) uniformly over eligible histories, with

\[ M(K_0)=\mathbb E\max_{0\le d\le b}
 e^{-4\pi s K_0 d^2}\prod_l
 (1-\sin^2 J_l\,\sin^2(2b-2d))^{s/2},\]

for a rate-\(\beta\) Poisson process on \([0,K_0]\). Indeed for any sequence of histories the block count converges in total variation to this Poisson count. Conditional on the count use common uniform times and angles, then bounded reverse Fatou and (1). Iteration bounds the moment by \(e^{-\alpha BL}+(M(K_0)+o(1))^{\lfloor L/K_0\rfloor}\).

Round \(d\) up on a finite mesh of spacing at most \(\delta\) ending at \(b\). Each modulus increases, while the exponential costs a factor at most \(e^{8\pi s b\delta K_0}\). Bound the maximum by the sum over mesh points and use the Poisson product formula at each. Hence \(M(K_0)\le(\#\text{mesh})\exp[(8\pi s b\delta-A(s))K_0]\). Taking \(t\) large, then \(K_0\) large, \(\delta\) small and \(B\) arbitrarily large proves the upper bound for every \(s>0\).

\subsection{Small orders}\label{small-orders}

Let \(\beta>0\) be finite and \(0<s<2\). Write \(u=\sqrt y\) for the angular displacement from \(\theta_0\) toward its nearer endpoint, \(0\le y\le b^2\), and \(q(y)\) for the resulting density. This choice maximizes the squared modulus at the given distance. Capping the distance at \(b\) can only improve the objective. With angular integrals normalized as before, set

\[ H_y(J)=|\phi_{q(y)}(J)|^2=1-\sin^2 J\sin^2(2b-2\sqrt y).\]

This is increasing and strictly concave in \(y\) for almost every \(J\). Indeed the derivative is proportional to \(\sin(4b-4u)/u\). Its decrease follows from \(\sin v+(4b-v)\cos v\ge0\) on \([0,4b]\), by differentiating the left side and using \(4b\le\pi\).

Thus \(A(s)=\min_y[4\pi s y+\beta(1-\int H_y^{s/2})]\) has a unique minimizer \(y_*\), strictly below \(b^2\) by the endpoint derivative. Write \(H_*=H_{y_*}\), \(\phi_*=\phi_{q(y_*)}\). The weight \(w=H_*^{s/2-1}\) is integrable. The only issue is \(b=\pi/4\) and \(y_*=0\). In this case \(H_0=\cos^2 J\) and \(\partial_y H_0=4\sin^2 J\). For \(s\le1\) the right derivative of \(\int H_y^{s/2}\) at zero is infinite by monotone convergence of the secants, excluding that minimum. For \(s>1\) the weight is integrable there. For \(b<\pi/4\) an infinite derivative likewise excludes \(y_*=0\). Consequently the convex function

\[ G(y)=8\pi y-\beta\int w(H_y-H_*)\]

also has its minimum at \(y_*\), since its derivative there is \(2/s\) times the original derivative, including the one-sided case.

Form \(\Phi=\prod\phi_*(J)\) over the probe rings and change the law of the clock and angles by \(|\Phi|^s/Z\) where \(Z=\exp[\lambda t(\int H_*^{s/2}-1)]\). For \(X=C/\Phi\), defined almost surely, the new law satisfies

\[ \mathbb E_* X\ \ge\ e^{-(4\pi y_*+o(1))L},\qquad
 \mathbb E_* |X|^2\ \le\ e^{-(8\pi y_*+o(1))L}.\]

For the first assertion use the classical witness with \(h=\phi_* w\), dividing by \(Z\). All integrals are finite. The potential can have either sign, which preserves entrywise positivity after a scalar shift. Its trial value cancels the normalization.

For the second assertion evaluate \(\mathbb E[|C|^2\prod w(J)]/Z\). Apply the block upper bound at order two to the Poisson intensity \(\lambda w(J)dJ/(2\pi)\). The proof never required uniform angles. The change of Poisson normalization contributes \(\lambda t\int w(1-H_*)\) to the log moment, so the lower bound on the decay rate is \(\min_y G(y)=8\pi y_*\). This proves the second assertion.

The two bounds squeeze \(\log\mathbb E_*|X|^s/L\) to \(-4\pi s y_*\) by monotonicity of power means and log convexity between \(s,1,2\) when \(s<1\). Multiply by \(Z\) to obtain the formula for \(A(s)\).

\subsection{Upper tails, including missing slopes}\label{upper-tails-including-missing-slopes}

Markov gives the upper bound on probability. For \(\beta=0\) no rings has probability \(e^{-o(L)}\), so suppose \(\beta>0\). Write \(h_d(J)=\sqrt{H_{d^2}(J)}\). Then

\[ A(s)=\min_d f(s,d),\qquad
 f(s,d)=4\pi s d^2+\beta(1-\int h_d^s)\]

is concave in \(s\) as a minimum of concave functions. Its right derivative at zero is \(D_0\). Indeed \(\log h_d\) lies between \(\log|\cos J|\) and zero, giving uniform differentiation by the integrable squared logarithm. Also \(\int\log h_d=2\log\cos(b-d)\) by expanding the log after factoring the larger coefficient in \(\phi_q\), taking the endpoint by domination. Thus \(I(x)=0\) exactly when \(x\ge D_0\). At \(x=0\), \(I(0)=\beta\) because \(A(s)\le\beta\) and the optimizer tends to \(d=0\) as \(s\to\infty\), forcing \(\int h_d^s\to0\). No probe rings achieves this probability exponent.

Fix \(0<x<D_0\). The supremum defining \(I(x)\) is attained at some finite \(s>0\). Among minimizers of \(f(s,\cdot)\) choose up to two displacements \(d_i\) with weights \(\gamma_i\) summing to one such that

\[ x=\sum_i\gamma_i\partial_s f(s,d_i)=c+m,\quad
 c=4\pi\sum_i\gamma_i d_i^2,\qquad
 m=-\beta\sum_i\gamma_i\int h_{d_i}^s\log h_{d_i}.\]

The right and left derivatives of the minimum are the smallest and largest partial derivatives on its minimizing set. This follows by testing current and nearby minimizers against each other and using compactness and continuity of the partial derivative. For \(s<2\) only one displacement is needed.

Use successive time intervals of lengths \(\gamma_i t\), and in interval \(i\) take the product \(\Phi\) there with density \(q(d_i^2)\), toward the \textbf{same} endpoint in both intervals. Denote the product across all intervals again by \(\Phi\) and tilt the whole experiment by \(|\Phi|^s/Z\) as before. Then

\[ -L^{-1}\log Z=A(s)-sc+o(1),\qquad
 \mathbb E_* X\ge e^{-(c+o(1))L},\qquad
 \mathbb E_*|X|^a\le e^{-(ac+o(1))L}\]

for \(X=C/\Phi\) and some \(a>1\). For \(s<2\) these are the bounds just proved with \(a=2\). For \(s\ge2\) use \(a=s\), since the last expectation is \(\mathbb E|C|^s/Z\).

For the lower bound on \(\mathbb E_* X\) with two intervals the tilted one-copy calculation is a classical exclusion expectation with two successive real potentials. The corresponding path weights are both monotone in the same direction. In fact the difference \(a_0-a_1\) of the two diagonal coefficients for density \(q\) is \(2(1-2q)\int\sin^2 J\,|\phi_q|^{s-2}\). Conditional on the configuration at the join, the two path weights are independent. Their conditional means are monotone in that configuration by reversibility under the product equilibrium law and running common exchange clocks from ordered configurations. The product law is positively associated by induction on coordinates using the scalar covariance inequality. The joint expectation therefore dominates the product of the two stationary expectations. Apply the one-interval trial separately to each, with the same radius \(R=\sqrt t/\log t\) as before. Each trial potential cancels its own normalization, proving the claimed bound.

Under the tilted law, \(-\log|\Phi|/L\) is exponentially concentrated within any fixed \(\delta>0\) of \(m\). The rings have intensities multiplied by \(h_{d_i}^s\), so their log moment generating functions per \(L\) converge near zero by the Poisson formula, with derivative \(m\) at zero. Apply the two exponential Markov bounds. By Holder with \(a>1\), the contribution of the exceptional set to \(\mathbb E_*|X|\) is exponentially smaller than \(e^{-cL}\). So is the contribution where \(|X|<e^{-(c+\delta)L}\). A second application of Holder shows that the remaining event has tilted probability at least \(e^{-o(L)}\). On it

\[ |C|\ge e^{-(x+2\delta)L},\qquad
 Z|\Phi|^{-s}\ge e^{-(I(x)+s\delta+o(1))L}.\]

Undo the tilt. For a prescribed positive threshold exponent take \(x\) strictly below it, let \(\delta\downarrow0\) first, then approach the prescribed exponent or \(D_0\) from below. Continuity of the finite convex function \(I\) on \((0,\infty)\) proves the full tail formula.

\section{A common noise source can drive every probe}\label{sec:3}

Here is a simultaneous weak and strong coupling version. It allows correlated rotations with no independence assumption among the angles in one pulse. The key is to pay a spatial energy for the entire distribution of local displacements. Its mean square alone need not determine a joint pulse cost.

Take a fixed finite set of distinct probe sites, allowed to move with \(t\), and \(Q\) as above. Along with the bond clocks allow finitely many independent Poisson sources. Source \(j\) applies the simultaneous rotations with angle vector \(J\) of law \(\alpha_j\) on the torus, freshly sampled, at rate \(\lambda_j(t)\). Allow atoms and arbitrary dependence within a vector. Assume invariance under \(J\mapsto-J\) and \(\lambda_j(t)\log t\to\beta_j\in[0,\infty]\). An omitted site receives angle zero. Call a site pinned if some source with \(\beta_j=\infty\) has positive probability of \(\sin J_i\ne0\) there.

\begin{statementblock}{Theorem}{pulse}{Correlated rotations}

Minimize over \(d\) in the range of \(Q\) with entries in \([0,b]\) and \(d_i=b\) at pinned sites. Put \(h(v,J)=\sqrt{1-\sin^2(2(b-v))\sin^2 J}\). For each positive even \(r\) the rate of decay of the moment on scale \(L\) equals

\[ \min_d
 \left\{4\pi r\, d^\top Q^+d+
       \sum_{j:\beta_j<\infty}\beta_j
       \int\left(1-\prod_i h(d_i,J_i)^r\right)d\alpha_j(J)\right\}.\]

Here \(Q^+\) is the inverse on the range and zero on the kernel. In particular the whole result uses only one scalar displacement per site, even though different probes can be in different mixtures of replica pairings. If every site is pinned the rate extends linearly to every positive real order, as in the strong-coupling case above.

\end{statementblock}

The matrix \(Q\) is positive semidefinite by the flow or potential calculation above. Feasibility follows also directly. The triangle inequality on distances gives \(Q_{ij}\ge\min(Q_{il},Q_{lj})\). Thus \(Q\) is the integral from zero to one of equivalence matrices at levels \(s\), identifying indices with \(Q_{ij}\ge s\). Levels near one give the partition by \(Q_{ij}=1\). The kernel comprises exactly the vectors summing to zero in each class of that partition, so the constant vector is admissible.

\subsection{One classical trial field}\label{one-classical-trial-field}

For a feasible \(d\) use the radial potentials \(u_i\) from the survival proof. Put \(w=Q^+d\). The field \(2\sum_i w_i u_i/\log t\) approaches \(d_l\) uniformly on the cell about each site \(l\). Its Dirichlet integral is \((4\pi d^\top Q^+d+o(1))/\log t\). Clip to \([0,b]\). To enforce the value \(b\) exactly at pinned sites first multiply by a factor \(1+o(1)\) large enough there. This is possible because \(b>0\), and costs a factor \(1+o(1)\) in the energy bound. Move \(\theta_0\) toward the nearer endpoint by the clipped displacement, and take cell averages. The angle field has the requisite energy and modifies only \(o(t/\log t)\) sites.

In the classical witness use the resulting trial occupancies \(q_i\) and replace the single-site \(\phi\) by \(\Phi=\prod_i\phi_{q_i}(J_i)\) in each mark. The potential on the occupation string \(z\) now uses the average of

\[ \exp(i\sum_i J_i(1-2z_i))\,\overline{\Phi}|\Phi|^{r-2}.\]

For \(r=2\) the factor after the exponential is simply \(\overline{\Phi}\), including at \(\Phi=0\). This average is real by inversion symmetry and at most one. Under the product trial law its expectation equals \(\int|\Phi|^r d\alpha_j\). Thus the same semigroup and Hölder calculation gives exactly the claimed upper bound on the rate. Each infinite-rate term costs zero already at finite time since every affected occupancy is at the endpoint or the rotation has modulus-one characteristic function.

\subsection{A quantile at each site}\label{a-quantile-at-each-site}

Each pulse projection is replaced by a diagonal self-adjoint contraction, averaging the phase with its given law. Its defect \(I-T\) is positive semidefinite. The small-energy, local-limit and distant-boundary arguments are unchanged. Joint local limits are mixtures of products of the previously described components. Indeed after passing to subsequences, probes with bounded separation lie in one patch at fixed relative positions. The other patches are disjoint at any fixed radius. Apply the coherent-state argument simultaneously to large symmetric patches, with the union bound for failure of overlap in any. The mixing variables need not be independent.

For each local component \(P\) let \(\nu(P)\) put mass \(1/r\) at each of its \(r\) distances \(d_a(P)\) defined earlier. Write \(\nu_i\) for this probability law averaged over the mixing variables at site \(i\), and \(v_i\) for its increasing quantile on \((0,1)\). We claim

\[ \liminf (\log t)\,E_{\rm bonds}
        \ \ge\ 4\pi r\int_0^1 v(x)^\top Q^+v(x)\,dx,\qquad
                  v(x)\in{\rm ran}\, Q\quad\text{a.e.}        \tag{5}\]

Take limits along the chosen subsequence. Thus sites separated by subpolynomial distances have identical limiting displacement laws.

A bound on each coordinate separately could lose the constant. Smooth the distances on the simplex by

\[ u_a(P)=b+\chi(P(x_a\ne y_a))(f_\epsilon(q_a)-b)\]

with the preceding plateau and cutoff. On product components their centered derivatives in a random symbol are orthogonal, each of variance at most \(1/4\). Only matched varying bits contribute, independently, with variance \(q_a(1-q_a)(f_\epsilon'(q_a))^2\). All other derivatives vanish after centering by the plateau and mismatch condition.

Send the uniform mixture of the \(u_a\) through a smooth random perturbation into \([0,b]\) by contracting the interval slightly about its center, adding smooth centered noise of radius smaller than the resulting margin, and mixing in an \(\epsilon\) fraction of uniform measure. Take the contraction loss and radius tending to zero with \(\epsilon\). Denote the resulting law by \(D(P)\). It approximates \(\nu(P)\) uniformly in mean squared transport cost on product components. Its density is smooth and bounded below for fixed \(\epsilon\).

On the translated empirical block of the preceding proof put \(\xi_z=\mathbb E_\psi D(\widehat P_z)\) and take its quantile \(V_z\) as a vector of \(L^2(0,1)\). For every real unit vector \(l\) there, linearize \(\langle l,V_z\rangle\) in the law at \(\xi_z\). Its differential on a signed measure \(\Delta\) of zero mass has form \(\int a\,d\Delta\), where

\[              a'(y)=l(F_{\xi_z}(y)),\qquad
              \int|a'|^2\,d\xi_z=1 .\]

Here \(F_{\xi_z}\) is the cumulative distribution. Differentiate its inverse and integrate by parts. The quantile map has uniformly bounded quadratic remainder in the \(C^1\) density norm for the smoothed laws, by the inverse equation and uniform bounds on density derivatives. The functions \(a\) with \(a(0)=0\) have uniformly bounded \(L^2\) derivative and supremum for fixed smoothing.

At a product component the derivative variance of \(P\mapsto\int a\,dD(P)\) is bounded by

\[                \frac1{4r}\int |a'|^2\,dD(P).\]

Differentiate the mixture under smoothing, use orthogonality and apply Jensen to the averaged derivative at each perturbed location. The contraction and the uniform fraction only reduce the bound. Upon averaging, \(D(P)\) has mean law equal to the limiting \(\xi_z\) as \(m\) grows. This use of the derivative normalization is uniform over \(l\) because the densities converge uniformly, are bounded below and \(\int |a'|^2dy\) is uniformly bounded. The convergence follows from the multinomial variance bound and the fixed smooth kernel.

Translate the offsets one at a time as in the scalar calculation. The sum of the changes in the linearized statistic is bounded by

\[ \left(\frac1{\sqrt r}+o_m(1)+o_t(1)\right)
 \sqrt{\frac1m\sum_u \langle I-S_{(z+u,z+u+e)}\rangle_\psi } .\]

Indeed the scaled mean square of a change has upper limit twice the preceding variance bound. The empirical Taylor errors are uniform since integrating \(a\) against the smooth kernel gives uniformly bounded derivatives at fixed smoothing. For the quadratic remainder in the quantile linearization, the change of density in \(C^1\) is at most a fixed constant times the same square root. Apply the swap inequality to each kernel evaluation and its first spatial derivative using bounded differences of order \(1/m\). The square root tends uniformly to zero by the total energy bound. Taking the supremum over \(l\) gives the vector difference bound with the same constant. Summing squared norms controls the field energy by \((1/r+o(1))E_{\rm bonds}\).

The disk averages tend to the zero vector in the successive limits by the same distant-boundary estimate applied to the second moment of \(D\) and Jensen. At the probes the quantiles converge in \(L^2\) to the \(v_i\) by bounded support and weak convergence (pointwise convergence at continuity points of the limiting quantile). In all these arguments take \(t\to\infty\) first, then \(m\to\infty\), then remove the smoothing.

Multiply the individual currents by arbitrary real Hilbert vectors \(l_i\). Their mutual energies divided by \(\log t\) converge to \(Q_{ij}/(4\pi)\) by the preceding computation of cross terms. The current inequality gives

\[ \big(\sum_i\langle l_i,v_i\rangle\big)^2
 \le \frac{\liminf(\log t)E_{\rm bonds}}{4\pi r}
            \sum_{ij}Q_{ij}\langle l_i,l_j\rangle\]

along the selected sequence (pass to a further subsequence attaining the lower limit). Testing kernel directions and then taking \(l=Q^+v\) gives (5).

\subsection{Why the worst correlation costs no additional optimization}\label{why-the-worst-correlation-costs-no-additional-optimization}

Given the local components and angles, the magnitude of the conditional phase mean at site \(i\) is at most \(\prod_a h(d_a(P_i),J_i)\). Indeed each matched varying bit is independent and gives a factor with magnitude at most the displayed one, since moving toward the nearer endpoint decreases \(\sin(2\theta)\) fastest. The remaining factors cost at most one. Multiply over sites, group by leg and apply the arithmetic-geometric mean to the \(r\) products raised to power \(r\). After averaging over components and choosing a common uniform leg, the resulting upper bound is the expectation of \(\prod_i h(d_i,J_i)^r\) under some coupling of the \(\nu_i\). Each factor increases with displacement. The largest such expectation is obtained by using the \textbf{same} uniform quantile variable at every site. Indeed write the factors as integrals of their superlevel indicators. The intersection probability cannot exceed the smallest marginal, attained for nested upper intervals.

Consequently the limiting penalty for each source is at least the integral of the stated penalty evaluated on \(v(x)\) over \(0<x<1\). Infinite coefficients force \(v_i=b\) almost everywhere at pinned sites. Adding (5) gives an average of feasible deterministic costs, at least the claimed minimum. The opposite inequality came from the single trial field. When all sites are pinned the formula is linear in even order and the interpolation argument applies. With finite nonzero coefficients the optimization may depend on order, so this last argument does not supply fractional moments in general.

\section{The first absolute moment has no positive threshold at half filling}\label{sec:4}

Suppose each finite-strength pulse acts on just one site. Several such clocks are allowed, and the pins may still come from joint sources. The variational formula holds also for \textbf{every real order \(0<s\le2\)}, replacing \(r\) by \(s\). At half filling and a single uniform-angle source the second moment has onset at \(4\pi\), while the first absolute moment already favors depletion at \textbf{every} positive scaled coupling.

\subsection{Linearizing the moment order by changing the clock}\label{linearizing-the-moment-order-by-changing-the-clock}

Write \(A(d)=4\pi d^\top Q^+d\) on the feasible set. It is convex also in \(w_i=\sin^2(2(b-d_i))\) on \([0,\sin^2(2b)]\), with equality of variables within the classes \(Q_{ij}=1\) and zeros at pins.

Take the nested partitions at levels \(0<s'<1\) of \(Q\) described above. Each class persisting over an interval gives a tree edge of that length, splitting into its children at the next level. Attach all initial edges to a common root fixed at displacement zero. The matrix summing edge increments on paths to the leaves, with columns multiplied by square roots of lengths, has Gram matrix on rows \(Q\) since shared lengths equal \(Q_{ij}\). Thus \(A/(4\pi)\) is the minimum of the sum of squared displacement drops divided by edge lengths, by least squares. Clip the internal values to \([0,b]\). In \(w\) coordinates a squared drop is the minimum action along that edge parametrized by the unit interval with integrand

\[                      \frac{\dot w^2}{16 w(1-w)} .\]

Indeed the angular coordinate is \(\tfrac12\arcsin\sqrt w\). Use linear interpolation in that coordinate. The reverse inequality follows by Cauchy-Schwarz, first truncating the coordinate away from the endpoints. The integrand is jointly convex, as the squared-over-linear function decreases in its denominator and \(w(1-w)\) is concave. Use its closed limiting values at endpoints. Interpolating paths proves convexity of the minimum.

Write \(\int d\gamma\) for summation over finite-strength sources including their index, weighted by \(\beta_j d\alpha_j\). For an angle \(J\) of source \(j\) acting at site \(i(j)\) write \(H(w)=1-w_{i(j)}\sin^2 J\). For fixed \(0<\epsilon<1\) minimize

\[       s A(w)+\int [1-(H(w)+\epsilon)^{s/2}]\,d\gamma .\]

At a minimizer \(w_*\) put \(a=\sqrt{H(w_*)+\epsilon}\). Then \(w_*\) minimizes

\[                2 A(w)+\int a^{s-2}(1-H(w))\,d\gamma .\]

Indeed the one-sided derivatives along all segments at \(w_*\) are the same up to \(s/2\) and the latter objective is convex. This reasoning also works at boundary points by one-sided limits.

Change the intensity measures of the finite-strength clocks by the multiplier \(a^s\), leaving all else fixed. Denote this law by a prime. Put \(Y=|C|/\prod a\) with the product over the changed rings. The Poisson density formula gives

\[ -L^{-1}\log\mathbb E|C|^s
       =\int(1-a^s)\,d\gamma-L^{-1}\log\mathbb E'Y^s+o(1).\]

Change the clocks again for the second moment, this time to \(a^{s-2}\) times their original intensity. These laws are fixed multiples of the original rates with fixed symmetric mark distributions. The even theorem and the minimizing property give

\[ -L^{-1}\log\mathbb E'Y^2
   =2A(w_*)+\int a^{s-2}(a^2-H(w_*))\,d\gamma+o(1).\]

For the first moment use the trial field at \(w_*\), with limiting occupancies \(q_i\). Inside the primed expectation of \(C\), multiply by \(\overline{\phi_{q_{i(j)}}(J)}/a^2\) per changed ring of source \(j\), of modulus at most \(1/a\). At an unchanged pin source multiply by the conjugate of the product of the trial phases, of modulus one. The resulting expectation is real and nonnegative by the same one-copy semigroup comparison. Its diagonal potential may now be negative, which preserves positivity of the exponential kernel (shift the entire operator by a scalar). At the trial field its changed-clock contribution is \(\int a^{s-2}(a^2-H(w_*))\,d\gamma\) in the limit. The unchanged source has zero trial cost exactly. Thus

\[ -L^{-1}\log\mathbb E'Y
    \le A(w_*)+\int a^{s-2}\epsilon\,d\gamma+o(1).\]

The excess is \(O(\epsilon^{s/2})\). Log convexity in the moment order now bounds \(-L^{-1}\log\mathbb E'Y^s\) within \(O_s(\epsilon^{s/2})+o(1)\) of \(s A(w_*)\). For \(s<1\) interpolate the first moment between \(s\) and two. For \(s>1\) use Jensen at one, and for the opposite bound always use two. Remove the regularization by uniform convergence. This step never divides by a vanishing characteristic function.

\subsection{The onset as a function of order}\label{the-onset-as-a-function-of-order}

At half filling take one uniform-angle source with finite strength \(\beta\). For \(0<s\le2\) the minimizing displacement \(d\) is zero exactly for

\[  \beta\le \beta_c(s)=
          \frac{2\pi}{\mathbb E_J[\sin^2 J\,|\cos J|^{s-2}]},\]

with reciprocal infinity read as zero. Indeed \(w=\cos^2(2d)\) and \(dA/dw=-\pi\) at one. The derivative test at the endpoint gives the formula. The angular cost is strictly convex in \(w\) on the interior by strict increase of \(d/\sin(4d)\) in \(d\), with infinite negative derivative at zero. Thus above onset the optimum is unique and interior. For \(s=2\) one gets \(4\pi\). At every \(0<s\le1\) the threshold vanishes.

For example at \(s=1\) and \(\beta\downarrow0\),

\[                  d=\exp(-\pi^2/\beta+O(1)).\]

In fact \(d\to0\) by the variational formula. The derivative equation gives \(\pi+O(d^2)\) equal to \(\beta/2\) times the mean of \(\sin^2 J/\sqrt{\cos^2 J+\sin^2(2d)\sin^2 J}\). The mean is \((2/\pi)\log(1/d)+O(1)\) by integrating around each of the two simple zeros of cosine, replacing the denominator locally by \(\sqrt{u^2+4d^2}\) at distance \(u\) with relative error \(O(u^2+d^2)\). This first gives exponential smallness and then the displayed precision. For \(0<s<1\) the same local integral has order \(d^{s-1}\) with power \(s/2-1\) on the squared denominator, giving \(d\asymp_s \beta^{1/(1-s)}\).

The angle displacement is a variational optimizer. The claim is about annealed moments, with no assumption or conclusion that a typical measured bath has that displacement.

\section{Every higher even moment has one discontinuous transition}\label{sec:5}

At half filling with one uniform-angle source the second moment starts to favor displacement continuously at \(\beta=4\pi\). For \textbf{every} even order \(r=2m\ge4\) the onset is instead a jump. There is exactly one coexistence value. At it the undisplaced solution and one strictly displaced solution give the same rate. Above it the optimal displacement is unique, increases analytically and tends to \(\pi/4\) as \(\beta\to\infty\). These are statements about the minimizing \textbf{distance}. The two directions of departure from half filling are equivalent.

Put \(x=\sin^2(2d)\), \(U(x)=(\arcsin\sqrt{x})^2\) and \(c_j=4^{-j}\binom{2j}{j}\). Define

\[      F_m(x)=\mathbb E_J(\cos^2 J+x\sin^2 J)^m
            =\sum_{j=0}^m c_j c_{m-j} x^j .\]

The last identity follows by integrating the binomial expansion, using the beta integral for each even power of sine and cosine. The rate is the minimum of \(\pi r U(x)+\beta(1-F_m(x))\) on \([0,1]\). Its transition is at

\[       \beta_c(r)=\pi r\left(
            \max_{0<x\le1}\frac{F_m(x)-F_m(0)}{U(x)}
                                  \right)^{-1}.\]

The maximizing \(x_m\) is unique and strictly between zero and one. The jump is to \(d_m=\tfrac12\arcsin\sqrt{x_m}\).

To prove this, use \([x^j]U=1/(2j^2 c_j)\) for \(j\ge1\), for example by comparing coefficients in \(2x(1-x)U''+(1-2x)U'=1\) with \(U'(0)=1\). The ratios of the coefficients of \(F_m\) to those of \(U\) are \(2j^2c_j^2 c_{m-j}\) for \(1\le j\le m\), strictly increasing since \(j c_j\) increases and \(c_j\) decreases. Thereafter they vanish. Thus the quotient in the maximum starts by increasing. It decreases near one because \(U'\) diverges there. The maximum is interior and strictly exceeds the limit at zero.

For any \(\beta>0\), the derivative of the objective has at most two zeros in \((0,1)\) counting multiplicity. Its power series coefficients can have only a positive run, a negative run and a positive tail, ignoring zeros and allowing missing runs. If there is a negative run, divide by the power of \(x\) of its first term and differentiate. The resulting series has only negative terms followed by positive ones in increasing order of powers. It has at most one zero, simple if present, by dividing by the power of the first positive term and using monotonicity. Rolle\textquotesingle s theorem gives the claim. The argument applies to the convergent series throughout the open interval.

Since the objective is increasing near one, there can be at most one interior local minimum, with strictly positive second derivative. Comparing with the value at zero now proves uniqueness of \(x_m\), the tie there and the two regimes. The implicit function theorem and \(F_m'>0\) give analytic dependence and strict increase on the positive branch. Compactness and strict maximality of \(F_m\) at one give its limit as \(\beta\to\infty\).

As \(m\to\infty\) the jump approaches the full distance and

\[  d_m=\frac{\pi}{4}-\frac{2+o(1)}{\pi m},\qquad
  \frac{\beta_c(2m)}{2m}
     =\frac{\pi^3}{4}\left(1+\frac{1}{\sqrt{\pi m}}+O(1/m)\right).\]

Indeed \(F_m\) and \(F_m'\) tend uniformly to zero on \([0,1-\delta]\) for fixed \(\delta>0\). For the derivative use \(m\sin^2 J\exp(-(m-1)\delta\sin^2 J)\) and dominated convergence. Hence \(x_m\to1\) by comparing with the quotient at one. The same comparison gives \(F_m(x_m)\to1\). Write \(x_m=\cos^2 t_m\). Since \(\sin^2 J\ge1/2\) on a set of positive measure, the last limit forces \(mt_m^2\to0\). Differentiating \(F_m(\cos^2 t)\) at \(t_m\) now gives \(-(1+o(1))mt_m\). The logarithmic derivative of \(F_m(\cos^2 t)-F_m(0)\) there equals that of \((\pi/2-t)^2\). Thus \(mt_m\to4/\pi\). Substitute this in the quotient, using \(1-F_m(x_m)=O(mt_m^2)\) and \(F_m(0)=c_m\) with Stirling\textquotesingle s formula.

\section*{AI use declaration}
Under the author's direction, OpenAI coding agents wrote the paper,
compared prior work and developed all proofs, from the pairing cost
(Section~\ref{sec:1}) to real moments, shared pulses and transitions
(Sections~\ref{sec:2}--\ref{sec:5}). A separate AI reader checked the central
arguments. No external peer review or formal verification has occurred.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}